\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\usepackage{flushend}

\newcommand{\doi}[1]{doi: \href{https://doi.org/#1}{\nolinkurl{#1}}}
\hypersetup{pdftitle={Autonomous obstructions to independently noisy quantum routing},pdfauthor={Mark Gladden},pdfsubject={Exact finite-dimensional Lindblad embedding obstructions}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\spanop}{span}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\alg}{alg}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Diss}{\mathcal D}
\newcommand{\K}{\mathcal K}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\title{Autonomous obstructions to independently noisy quantum routing}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{9 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Can a permutation of quantum subsystems combined with independent local noise be the exact endpoint of one time-independent Lindblad generator on the same system? We classify independent depolarization and finite-level pure loss without restricting the locality or strength of the hypothetical generator: moved sites must be noiseless, and loss imposes number-linear phases at lossy fixed sites. Thermal qubits admit a transverse trace classification under spectral separation. Beyond that domain, a uniquely slow noisy three-cycle obeys an all-logarithm obstruction from physical operator-norm contraction and Fourier determinant winding. Keeping individual weighted column inequalities yields an imbalance-sensitive necessary bound, stronger than the mean-damping threshold $4\pi/(3\sqrt3)$. It excludes the resonant family with local integrated population decays $(\gamma/3,\gamma/3,7\gamma/3,2\gamma)$ for every $\gamma>0$, at arbitrary physical bath biases and with no output rotations; the Choi rank is full at interior biases. This also resolves the rates $(1,1,1,2)$ resonance without using the invalid full-transverse compression trace. The bounds are necessary, not a general thermal classification or a sharp embedding threshold. Modular Lean proofs join concrete 256-coordinate endpoints, whole slow sectors, genuine exponentials, actual four-qubit operator norms and positive maps, with the remaining physical representation assumptions explicit. All physical conclusions concern arbitrary inputs on the complete displayed tensor product.
\end{abstract}
\vspace{0.6em}]

\section{Introduction}
A noisy quantum router can be specified by two operations: move each input factor to its assigned output and apply independent noise. Implementing those operations successively is straightforward. Reproducing their exact composition by one autonomous evolution is a different question. We ask whether a prescribed channel equals $e^L$, where $L$ is a time-independent Gorini--Kossakowski--Sudarshan--Lindblad (GKSL) generator on the same finite system~\cite{gks1976,lindblad1976}. Every input factor is arbitrary, including correlations with other factors and an untouched reference. There is no auxiliary register with a prescribed initial state.

The embedding question belongs to a well-developed literature. Wolf, Eisert, Cubitt, and Cirac formulate conditional-complete-positivity tests for candidate logarithms~\cite{wolf2008snapshot}, and Cubitt, Eisert, and Wolf establish the difficulty of the decision problem as dimension grows~\cite{cubitt2012}. Schnell, Eckardt, and Denisov show that a driven Markovian evolution need not have an autonomous Floquet generator~\cite{schnell2020}; Dinc, Eckardt, and Schnell develop spectral unwinding for this problem~\cite{dinc2025}. At the gate-modeling level, Di Bartolomeo et al. and Malekakhlagh et al. distinguish noise appended to a gate from noise acting during it~\cite{dibartolomeo2023,malekakhlagh2025}. Removing an ideal gate or applying Pauli twirling can change the embedding question~\cite{kattemolle2026}.

Here the endpoint is specified exactly: a routed product of local channels. The unknown generator may contain arbitrary many-body Hamiltonians and complex collective jumps. We obtain two complete family classifications, one classification under a spectral hypothesis, and a branch-independent obstruction beyond that hypothesis. Independent depolarization and finite-level pure loss cannot accompany a moved noisy site. Thermal damping has the same restriction in the separated domain stated below. A different contraction argument bounds a uniquely slow three-cycle even when higher decay shells resonate, and excludes one full-rank resonant family at every positive damping. The full-input requirement is essential: uniform loss and routing can coincide with an autonomous evolution on a low-excitation subspace of the very same finite device (Fig.~\ref{fig:inputdomain}).

Two endpoint structures explain these restrictions. For depolarization, a permutation-period power isolates the full-support operator sector on all factors in noisy cycles. Its logarithmic volume saturates a positive trace identity, forcing every jump to be a sum of one-site terms. Retention of the source site then excludes routing, even when lower-support sectors resonate. For loss, the Choi support identifies a truncated polynomial algebra whose independent nilpotent generators cannot be permuted by the connected normalizer action. Thermal channels with $0<\eta<1$ and $|z|<1$ have full Choi rank; a product satisfying both conditions at every factor therefore makes that support criterion vacuous. An axis-weighted Pauli trace instead provides an obstruction under transverse spectral separation.

These arguments build directly on earlier structural results. Wolf and Cirac supply the global determinant identity~\cite[Theorem 6]{wolfcirac2008}; Wang, Piazza, and Luitz provide a close Pauli-counting antecedent~\cite{wang2020}; Fagnola and Rebolledo characterize semigroup trajectory support~\cite[Theorems 6--7]{fagnolarebolledo2015}; and D\'iaz, Liendo, Manzano-Flores, and Regeta analyze the relevant monomial-algebra components~\cite{diaz2026}. Our contribution is to derive the stated routed-product classifications and trace witnesses from these inputs. The trace-saturation thermal classification retains its separation condition. The new three-cycle result instead isolates the slowest whole eigenspace and combines its physical norm geometry with Fourier determinant winding. Retaining each weighted column inequality reveals an unrestricted-damping resonant ray. Logarithmic-norm contractivity is standard~\cite{davydov2022}; the endpoint-specific contribution is the resulting all-branch bound and its weighted-cycle extension.

\begin{figure*}[t]
 \centering\includegraphics[width=0.94\textwidth]{figures/input_domain.pdf}
 \caption{The input domain changes the answer, even for the same pair of qutrits. Each lattice point is a number-basis state $|n_1,n_2\rangle$. (a) A swap followed or preceded by identical independent loss, $0<\eta<1$, has no autonomous embedding on the full nine-dimensional tensor product (Theorem~\ref{thm:loss}). (b) On the six-dimensional subspace $n_1+n_2\le2$, a hopping Hamiltonian and uniform loss realize that endpoint exactly on every supported operator, including coherences (Section~\ref{sec:restricted}). Lines show number-conserving hopping within this subspace, not a channel or a fitted dynamical trajectory. The construction uses established covariance of uniform optical loss~\cite[Section II.C]{oszmaniec2018}.}\label{fig:inputdomain}
\end{figure*}

\section{Model and classification statements}\label{sec:model}
Let $\mathcal H=(\C^d)^{\otimes N}$, with $d\ge2$ and $N\ge1$. The permutation unitary obeys $U_\pi A_iU_\pi^\dagger=A_{\pi(i)}$. Write
\begin{equation}\label{eq:endpoint}
 U=(\bigotimes_i V_i)U_\pi,\qquad
 \Phi=\Ad_U\circ\bigotimes_i C_i.
\end{equation}
Here $\Ad_U(\rho)=U\rho U^\dagger$. The final time is positive and absorbed into the generator. Set $E=\Phi^\dagger=e^G$, where $G=L^\dagger$ is Heisenberg GKSL. We distinguish ordinary matrix trace $\tr$ from superoperator trace $\Tr$, and normalize the Hilbert--Schmidt inner product by
\begin{equation}
 \ip AB=d^{-N}\tr(A^\dagger B).
\end{equation}
The notation $\norm{\cdot}_2$ for matrices uses this normalization; induced superoperator norms are $\norm{\cdot}_{2\to2}$. We use a traceless jump gauge:
\begin{equation}\label{eq:gksl}
 G(A)=i[H,A]+\sum_\alpha\left(J_\alpha^\dagger A J_\alpha
 -\tfrac12\{J_\alpha^\dagger J_\alpha,A\}\right).
\end{equation}
Identity coefficients of jumps are absorbed into $H$. No locality, covariance, body-order, or strength bound is assumed unless explicitly stated.

\begin{theorem}[Independent depolarization]\label{thm:depol}
In \eqref{eq:endpoint}, take arbitrary onsite unitaries and
\begin{equation}
 C_i(\rho)=p_i\rho+(1-p_i)\tr(\rho)I/d,\quad 0\le p_i\le1.
\end{equation}
Then $\Phi$ is autonomous if and only if
\begin{equation}\label{eq:depolcriterion}
 p_i>0\text{ for all }i,\qquad
 \pi(i)\ne i\ \Longrightarrow\ p_i=1.
\end{equation}
No separation between lower-support sectors is required.
\end{theorem}

Define the truncated lowering operator and number operator by
\begin{equation}\label{eq:lowering}
 a=\sum_{r=1}^{d-1}\sqrt r\,|r-1\rangle\langle r|,
 \qquad n=a^\dagger a.
\end{equation}
For $0<\eta\le1$, finite-level pure loss has Kraus operators
\begin{equation}\label{eq:losskraus}
 C_k(\eta)=\sqrt{\frac{(1-\eta)^k}{k!}}\,\eta^{n/2}a^k,
 \quad 0\le k<d.
\end{equation}
At $\eta=1$ only $C_0$ remains; at zero use the continuous reset limit. The binomial identity gives trace preservation, and differentiating the matrix-unit action gives
\begin{equation}\label{eq:losslocal}
 \A_\eta=e^{(-\log\eta)\Diss[a]},\qquad
 \Diss[a](\rho)=a\rho a^\dagger-\tfrac12\{a^\dagger a,\rho\}.
\end{equation}

\begin{theorem}[Independent finite-level loss]\label{thm:loss}
Take $C_i=\A_{\eta_i}$ in \eqref{eq:endpoint}, with $0\le\eta_i\le1$ and arbitrary onsite unitaries. Then $\Phi$ is autonomous if and only if all $\eta_i>0$ and, whenever $\eta_i<1$,
\begin{equation}\label{eq:losscriterion}
 \pi(i)=i,\qquad V_i=e^{i\phi_i}e^{-i\theta_i n}
 \quad(\phi_i,\theta_i\in\R).
\end{equation}
There is no spectral nonresonance hypothesis. For $d\ge3$, arbitrary diagonal phases are insufficient.
\end{theorem}

For qubits define thermal damping by
\begin{equation}\label{eq:thermal}
 \begin{aligned}
 \A_{\eta,z}^\dagger(X)&=\sqrt\eta X,&
 \A_{\eta,z}^\dagger(Y)&=\sqrt\eta Y,\\
 \A_{\eta,z}^\dagger(Z)&=\eta Z+(1-\eta)zI,
 \end{aligned}
\end{equation}
where $z\in[-1,1]$ is the stationary polarization. The output rotations in the next theorem preserve the chosen transverse plane:
\begin{equation}\label{eq:planerotation}
 V_i=e^{-i\theta_iZ/2}X^{f_i},\qquad f_i\in\{0,1\},
\end{equation}
up to a scalar phase. A fixed simultaneous local change of axes throughout is allowed; an arbitrary output-only tilt is not included.

Assume temporarily that all $\eta_i>0$. A cycle is noisy if the product of its survivals is below one. Let $A$ be the union of noisy cycles and $B$ its complement. The restricted endpoint on $A$ is denoted $E_A$. Write
\begin{equation}
 T_i=\spanop_\C\{X_i,Y_i\},\qquad T_A=\bigoplus_{i\in A}T_i.
\end{equation}
The precise separation hypothesis is that for some integer $m>0$,
\begin{equation}\label{eq:separation}
 \spec(E_A^m|_{T_A})\cap
 \spec(E_A^m\text{ on }\mathcal L(\mathcal H_A)/T_A)
 =\varnothing.
\end{equation}
It concerns the \emph{entire} transverse sector and its quotient, not separation of a selected eigenvector. It is vacuous when $A$ is empty.

\begin{theorem}[Thermal routing in the separated domain]\label{thm:thermal}
Take $C_i=\A_{\eta_i,z_i}$ and \eqref{eq:planerotation} in \eqref{eq:endpoint}. For positive survivals assume \eqref{eq:separation}. Then $\Phi$ is autonomous if and only if all $\eta_i>0$ and
\begin{equation}\label{eq:thermalcriterion}
 \eta_i<1\ \Longrightarrow\ \pi(i)=i\ \text{and}\ f_i=0.
\end{equation}
A sufficient test for \eqref{eq:separation}, imposed only on $A$, is
\begin{equation}\label{eq:nr}
 \begin{gathered}
 a_i\ne\sum_{j\in A}e_ja_j,\\
 \text{for all }i\in A,\ e_j\in\{0,1,2\},\ \sum_j e_j\ne1,\\
 a_i=-\frac1{2|C|}\sum_{j\in C}\log\eta_j\quad(i\in C).
 \end{gathered}
\end{equation}
In particular, a single noisy cycle satisfies this test, as does $\max_i a_i<2\min_i a_i$.
\end{theorem}

Zero attenuation in any family makes the endpoint singular and is excluded by invertibility of finite matrix exponentials. The thermal trace theorem does not classify unequal-cycle resonances failing \eqref{eq:separation}; Theorem~\ref{thm:slowthermal} below resolves a subset through a different argument. It also does not classify arbitrary planar qubit channels merely from a positive determinant. These restrictions distinguish it from Theorems~\ref{thm:depol} and~\ref{thm:loss}.

\begin{theorem}[Weighted winding on a uniquely slow cycle]\label{thm:slowthermal}
In \eqref{eq:endpoint}, take $C_i=\A_{\eta_i,z_i}$, $V_i=I$, $0<\eta_i\le1$, and $z_i\in[-1,1]$. For each noisy permutation cycle $C$ define
\begin{equation}\label{eq:cyclemean}
 \gamma_C=-|C|^{-1}\sum_{i\in C}\log\eta_i.
\end{equation}
Suppose $C_*$ has length three, $\gamma:=\gamma_{C_*}>0$, and $\gamma_C>\gamma$ for every other noisy cycle. On its transverse sector choose positive site weights $d_i$ such that
\begin{equation}\label{eq:weightednormalizer}
 \begin{gathered}
 E_s=D(cP\otimes I_2)D^{-1},\quad c=e^{-\gamma/2},\\
 D=\diag(d_1,d_2,d_3)\otimes I_2.
 \end{gathered}
\end{equation}
where $P$ has the endpoint's cyclic orientation. Such weights exist. An autonomous GKSL embedding requires
\begin{equation}\label{eq:columnthreshold}
 \gamma\ge\kappa\left(\frac{d_1+d_2+d_3}{\min_i d_i}-1\right),
 \qquad \kappa:=\frac{2\pi}{3\sqrt3}.
\end{equation}
In particular, it requires
\begin{equation}\label{eq:windingthreshold}
 \gamma\ge\gamma_*:=2\kappa\simeq2.4184.
\end{equation}
Wholly noiseless cycles are permitted. Individual survivals within a noisy cycle may equal one.
\end{theorem}

The normalizer convention in \eqref{eq:weightednormalizer} fixes which ratios enter the bound. Common positive rescaling of $d$ and relabeling do not change \eqref{eq:columnthreshold}; arbitrary inversion of $d$ does. The right side equals $\gamma_*$ for constant $d$ and exceeds it otherwise. The rates include the endpoint time. Neither necessary bound is asserted sharp or sufficient.

\begin{corollary}[A full-rank resonant ray]\label{cor:resonantray}
On four qubits, route $(123)$, fix site four, and use no output rotations. For every $\gamma>0$, the local integrated population decays
\begin{equation}\label{eq:positiveray}
 (\gamma/3,\gamma/3,7\gamma/3,2\gamma)
\end{equation}
with arbitrary $z_i\in[-1,1]$ admit no autonomous GKSL embedding. The full-transverse separation hypothesis fails for every endpoint power. If all $|z_i|<1$, the endpoint has full Choi rank.
\end{corollary}

The simpler rates $(1,1,1,2)$ endpoint is also excluded by \eqref{eq:windingthreshold}, with $\gamma=1$ and constant $d$, at arbitrary physical biases. In contrast, the concrete rates $(1,1,7,6)$ from \eqref{eq:positiveray} have mean $\gamma=3>\gamma_*$ and require the stronger column argument. Both examples lie outside the older full-transverse separation hypothesis.

\section{Endpoint spectral geometry}\label{sec:spectral}
A logarithm always commutes with its exponential, but an endpoint-invariant subspace need not be generator invariant. The following standard separation argument specifies the needed step.

\begin{lemma}[All logarithms preserve a separated sector]\label{lem:closure}
Let $E=e^G$ on a finite-dimensional complex space and let $V$ be $E$-invariant. If the spectra of $E^m|_V$ and its quotient action are disjoint, then $G(V)\subseteq V$. If $G$ preserves Hermiticity and $V$ is Hermiticity stable, then
\begin{equation}\label{eq:logvolume}
 \Tr(G|_V)=\log|\det(E|_V)|.
\end{equation}
Furthermore $\det(E|_{V_{\R}})>0$, where $V_{\R}$ is its Hermitian real form.
\end{lemma}
\begin{proof}
In a basis beginning with $V$, write
\[
 E^m=\begin{pmatrix}C&D\\0&F\end{pmatrix},\qquad
 G=\begin{pmatrix}X&Y\\Z&W\end{pmatrix}.
\]
The lower-left block of $[G,E^m]=0$ is $ZC-FZ=0$. The Sylvester operator is invertible when the two spectra are disjoint, so $Z=0$. Now $e^{G|_V}=E|_V$. The trace is real in a Hermitian basis, and $\det e^{G|_V}=e^{\Tr(G|_V)}>0$, proving both assertions. Equivalently, one may use $E^m$ and divide the logarithmic volume by $m$.
\end{proof}

There is no primary-logarithm restriction in this lemma. Negative real determinants cannot be ignored by taking absolute values: \eqref{eq:logvolume} is only one necessary condition. Matrix logarithms can have continuous nonprimary freedom at degeneracies, as treated in the qubit embedding literature~\cite{davalos2019} and standard matrix-function theory~\cite{culver1966,higham2008}. Section~\ref{sec:resonance} gives a concrete obstruction to dropping separation.

\begin{lemma}[Noiseless complete factors split]\label{lem:split}
Suppose a powered Heisenberg endpoint has peripheral spectral subspace exactly $I_A\otimes\mathcal L(\mathcal H_B)$, and acts there as a unitary conjugation. Every GKSL embedding splits into a generator on $A$ and a Hamiltonian generator on $B$.
\end{lemma}
\begin{proof}
The peripheral spectrum is disjoint from the remaining spectrum, so the commutation argument preserves the full matrix algebra $\B=I_A\otimes\mathcal L(\mathcal H_B)$. Let $S_t=e^{tG}|_\B$. If $S_m$ is the endpoint automorphism, then for $0\le t\le m$,
\[
 S_t^{-1}=S_m^{-1}S_{m-t}
\]
is unital completely positive. Applying Schwarz to $S_t$ and its inverse shows equality in Schwarz, so every $S_t$ is a $*$-automorphism. The restricted generator is therefore a derivation. For $X\in\B$ its GKSL product defect is
\begin{equation}\label{eq:defectproduct}
 G(X^\dagger X)-G(X^\dagger)X-X^\dagger G(X)
 =\sum_\alpha[J_\alpha,X]^\dagger[J_\alpha,X]=0.
\end{equation}
Every summand is positive; thus every jump commutes with $\B$, and $J_\alpha=J_{\alpha,A}\otimes I_B$. The derivation on the full matrix factor $\B$ is inner. Subtracting its Hamiltonian from $H$ leaves an operator commuting with $\B$, giving
\[
 H=H_A\otimes I_B+I_A\otimes H_B.
\]
This is the claimed split.
\end{proof}
This is a finite-dimensional endpoint application of established noiseless-factor structure~\cite[Theorem 11]{deschamps2016}. No faithful stationary state on $A$ is required. Hasen\"ohrl and Caro give a broader normal-form treatment of generators with invariant $*$-algebras~\cite[Theorem 4 and Section 4.2]{hasenoehrl2023}. Here spectral separation and the CP inverse establish the all-times automorphism property from the endpoint.

\section{Depolarization from trace saturation}\label{sec:depol}
Put $s=d^2-1$ and choose Hermitian local basis elements $F_0=I,F_1,\ldots,F_s$ orthonormal for $d^{-1}\tr$. Their tensor products $F_Q$ are normalized, and $V_S$ denotes the span of strings with support exactly $S$. Expand traceless jumps as $J_\alpha=\sum_{Q\ne0}j_{\alpha Q}F_Q$ and define
\begin{equation}
 R_k=\sum_{\alpha,\,|\supp Q|=k}|j_{\alpha Q}|^2.
\end{equation}
Let $W_{\rm top}=V_{\{1,\ldots,N\}}$ and $\tau_{\rm top}=\Tr(P_{\rm top}GP_{\rm top})$. These compressions are defined even before invariance is known.

\begin{lemma}[Full-support equality witness]\label{lem:top}
For every generator \eqref{eq:gksl},
\begin{align}
 \Tr G&=-(s+1)^N\sum_{k=1}^N R_k,\label{eq:global}\\
 \frac{\tau_{\rm top}}{s^N}&=\sum_{k=1}^N[(-1/s)^k-1]R_k,\label{eq:top}\\
 \Xi:=\frac{\tau_{\rm top}}{s^N}
 -\frac{s+1}{s}\frac{\Tr G}{(s+1)^N}
 &=\sum_{k=1}^N[1/s+(-1/s)^k]R_k\ge0.\label{eq:xi}
\end{align}
Equality in \eqref{eq:xi} holds precisely when every jump is a sum of one-site operators.
\end{lemma}
\begin{proof}
Completeness of the Hermitian local basis gives
\begin{equation}\label{eq:completeness}
 \sum_{a=1}^s F_aXF_a=d\tr(X)I-X,\qquad
 \sum_{a=1}^s F_a^2=sI.
\end{equation}
The first map has eigenvalue $s$ on $I$ and $-1$ on traceless matrices. Its tensor power sends $F_Q$ to $s^{N-k}(-1)^kF_Q$ when $|\supp Q|=k$. Cyclicity of trace in the summed diagonal sandwich terms therefore leaves only equal tensor labels in the jump expansion. The anticommutators sum to $-s^N\norm{J_\alpha}_2^2$. Each Hamiltonian diagonal entry in a Hermitian basis vanishes. This proves \eqref{eq:top}. The same calculation over the full operator basis gives \eqref{eq:global}, the standard global trace identity in normalized form~\cite[Theorem 6]{wolfcirac2008}. Subtraction proves \eqref{eq:xi}. Since $s\ge3$, the coefficient is zero for $k=1$ and at least $1/s-1/s^3>0$ for every $k\ge2$. Nonnegative coefficient masses prove the equality statement.
\end{proof}
The equality permits complex collective jumps $J_\alpha=\sum_iJ_{\alpha i}$. It does not replace them by independent onsite dissipators.

\begin{lemma}[Source-site retention]\label{lem:retention}
If all jumps are one-body sums, then for traceless $A_i$,
\begin{equation}\label{eq:retention}
 G(A_i)\in\C I\oplus\bigoplus_{S\ni i}V_S.
\end{equation}
In particular, offsite one-body compression vanishes.
\end{lemma}
\begin{proof}
Every nonzero tensor term of $[H,A_i]$ has a traceless commutator at $i$. For a collective jump use
\begin{equation}\label{eq:disscomm}
 \Diss[J]^\dagger(A_i)
 =\tfrac12\left(J^\dagger[A_i,J]+[J^\dagger,A_i]J\right).
\end{equation}
Only the $i$-term occurs in each commutator. Cross terms with another site retain that traceless source-site commutator. Terms wholly on $i$ may have an identity part. Consequently no nonempty support omitting $i$ can occur, irrespective of complex coefficients.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:depol}]
Assume positive parameters. First suppose every permutation cycle has attenuation product below one. For a common multiple $m$ of the cycle lengths, $F=E^m$ is a tensor product. On the local traceless space it has the normal block $q_iR_i$, with $R_i$ orthogonal and
\begin{equation}\label{eq:qcycle}
 q_i=\left(\prod_{j\in C}p_j\right)^{m/|C|}\in(0,1)
 \quad (i\in C).
\end{equation}
Thus $F|_{V_S}$ has spectral modulus $q_S=\prod_{i\in S}q_i$. The full-support modulus is strictly smaller than every proper-support modulus, so every logarithm preserves $W_{\rm top}$. Put $\Gamma=-\sum_i\log p_i$. Lemma~\ref{lem:closure} and the full determinant give
\begin{equation}\label{eq:depolvolumes}
 \Tr G=-s(s+1)^{N-1}\Gamma,\qquad
 \tau_{\rm top}=-s^N\Gamma.
\end{equation}
For example, each $q_i$ occurs in $s(s+1)^{N-1}$ full-space eigenvalues, and $\sum_i\log q_i=-m\Gamma$. On the top sector every eigenvalue has modulus $\prod_iq_i$. This verifies both factors in \eqref{eq:depolvolumes}.

Equation~\eqref{eq:xi} is saturated, so Lemma~\ref{lem:retention} applies. Now compare $F$-eigenvalues only on the supports allowed in \eqref{eq:retention}. A one-site eigenvector at $i$ has modulus $q_i$. The identity has modulus one, while every allowed larger support has modulus $q_i\prod_{j\in S\setminus\{i\}}q_j<q_i$. Commutation $[G,F]=0$ therefore forces $G(V_{\{i\}})\subseteq V_{\{i\}}$. A nonzero routed endpoint cannot send this space to a different site. In particular, a collision $q_i=q_jq_k$ with $i\notin\{j,k\}$ is harmless: source retention already forbids it.

For general positive parameters, let $B$ contain the wholly noiseless cycles and $A$ all other cycles. The peripheral spectral subspace of $E^m$ is exactly $I_A\otimes\mathcal L(\mathcal H_B)$. Lemma~\ref{lem:split} removes $B$ from every hypothetical embedding, and the preceding argument on $A$ forces all its cycles to be fixed sites. This yields \eqref{eq:depolcriterion}. Sites with $p_i=1$ inside a noisy cycle cannot instead be removed individually.

Conversely, on each noisy fixed site choose $h_i$ with $e^{-ih_i}=V_i$ and set
\begin{equation}\label{eq:depolgenerator}
 L_i(\rho)=-i[h_i,\rho]+(-\log p_i)
 (\tr(\rho)I/d-\rho).
\end{equation}
Depolarization commutes with the Hamiltonian channel. On the remaining noiseless register choose a Hermitian logarithm of its complete unitary, including its permutation. These disjoint generators give \eqref{eq:endpoint}. A zero parameter makes $\Phi$ singular, completing the proof.
\end{proof}

For orientation, homogeneous qubits also admit a shorter two-shell witness. If $P_w$ projects onto Pauli weight $w$, then the sign enumerator $(1+3z)^{N-k}(1-z)^k$ yields
\begin{equation}\label{eq:shell}
 \begin{aligned}
 \tau_1&=-4\sum_k kR_k,\\
 \Delta:=\tau_2-3(N-1)\tau_1&=8\sum_k k(k-1)R_k\ge0.
 \end{aligned}
\end{equation}
Uniform depolarization separates every weight by modulus and sets $\Delta=0$. The full-support argument above is needed to remove the lower-sector separation requirement at unequal attenuations. The counting mechanism is closely related to established Pauli relaxation calculations~\cite{wang2020}; it is the endpoint equality and subsequent retention argument that do the structural work.

\section{Transverse Pauli obstruction}\label{sec:transverse}
For $N$ qubits, let $T=\bigoplus_iT_i$ and expand each traceless jump in Pauli strings. Define
\begin{equation}
 \begin{aligned}
 r_Q&=\sum_\alpha|j_{\alpha Q}|^2,\\
 w_\perp(Q)&=\#\{i:Q_i=X,Y\}+2\#\{i:Q_i=Z\}.
 \end{aligned}
\end{equation}

\begin{lemma}[Transverse exposing functional]\label{lem:transverse}
For an unrestricted GKSL generator,
\begin{equation}\label{eq:transversetrace}
 \tau_T=-2\sum_{Q\ne I}w_\perp(Q)r_Q,\qquad
 \Tr G=-4^N\sum_{Q\ne I}r_Q.
\end{equation}
Hence
\begin{equation}\label{eq:transversedefect}
 \xi(G):=-\tfrac12\tau_T+4^{-N}\Tr G
 =\sum_{Q\ne I}(w_\perp(Q)-1)r_Q\ge0.
\end{equation}
Equality holds exactly when every jump lies in $\spanop\{X_i,Y_i:i=1,\ldots,N\}$. At equality $P_jGP_i=0$ for $i\ne j$, with $P_i$ the transverse site projector.
\end{lemma}
\begin{proof}
For a Hermitian Pauli $P$, orthogonality cancels all unequal jump labels and
\[
 \ip P{G(P)}=\sum_{Q\ne I}r_Q(\epsilon(P,Q)-1),
\]
where $\epsilon(P,Q)=\pm1$ is the commutation sign. The Hamiltonian diagonal is zero. A local $X$ or $Y$ anticommutes with one of $X_i,Y_i$; a $Z$ anticommutes with both. Summing gives \eqref{eq:transversetrace}. Every nonidentity string has weight at least one, with equality precisely for a single $X_i$ or $Y_i$. This proves \eqref{eq:transversedefect} and its support conclusion. Finally
\[
 \tr(B_j[H,A_i])=\tr(H[A_i,B_j])=0
\]
for distinct sites. For the jumps, \eqref{eq:disscomm} leaves a traceless commutator at the source site in every cross term. Its overlap with $B_j$ is zero. This proves offsite compression cancellation, but does not prove $G(T)\subseteq T$.
\end{proof}

The local two-axis damping boundary is known~\cite{filippov2017collision,filippov2020phase,davalos2019}; general relaxation constraints are also established~\cite{chruscinski2021}. The lemma uses a spatially specified sector to constrain every global generator, including complex collective ones.

For an invertible endpoint whose entire $T$ satisfies Lemma~\ref{lem:closure}, put
\begin{equation}\label{eq:endpointdefects}
 \begin{aligned}
 \xi_E&=-\tfrac12\log|\det(E|_T)|+4^{-N}\log|\det E|,\\
 S_E&=-4^{-N}\log|\det E|.
 \end{aligned}
\end{equation}
Every embedding has $\xi(G)=\xi_E\ge0$. When $\xi_E=0$, both generator invariance and offsite cancellation hold; consequently $G|_T$ is block diagonal by site. The endpoint must preserve each $T_i$, and each real local block must have positive determinant.

\par\vspace{0pt}
\begin{samepage}
\begin{proposition}[Necessary planar product criterion]\label{prop:planar}
Suppose local qubit CPTP maps have Heisenberg form, in the order $I,X,Y,Z$,
\begin{equation}\label{eq:planarmatrix}
 C_i^\dagger=\begin{pmatrix}
 1&0&0&b_i\\
 0&(M_i)_{11}&(M_i)_{12}&0\\
 0&(M_i)_{21}&(M_i)_{22}&0\\
 0&0&0&d_i
 \end{pmatrix},\quad d_i=\det M_i\ne0.
\end{equation}
For their routed product, if the entire $T$ is separated from its quotient for some endpoint power, autonomy requires $\pi=\id$ and $\det M_i>0$ for every site.
\end{proposition}
\end{samepage}
\begin{proof}
A permutation of two-dimensional blocks has determinant $+1$, so
\begin{equation}\label{eq:planarvolumes}
 \begin{aligned}
 \log|\det(E|_T)|&=\sum_i\log|\det M_i|,\\
 \log|\det E|&=2\,4^{N-1}\sum_i\log|\det M_i|.
 \end{aligned}
\end{equation}
The second line uses $\det C_i^\dagger=(\det M_i)^2$ and the tensor determinant formula; unitary conjugation has determinant one. Thus $\xi_E=0$. The preceding argument makes every plane invariant under $E$, forbids nonidentity routing, and gives the local determinant signs.
\end{proof}
This proposition is necessary only. Positive local determinants do not establish separate embeddability of arbitrary maps \eqref{eq:planarmatrix}.

\subsection{Thermal spectral separation and converse}
We prove Theorem~\ref{thm:thermal}. The plane-preserving rotations \eqref{eq:planerotation} have transverse orientation $(-1)^{f_i}$. After relabeling factors to absorb the onsite decoration, both $\det M_i$ and the longitudinal multiplier acquire that same sign, so \eqref{eq:planarmatrix} still holds.

Let $m$ be twice a common multiple of the cycle lengths. On a noisy cycle $C$, the powered endpoint's local transverse block is $e^{-ma_i}$ times an orthogonal matrix, and its longitudinal affine block has eigenvalues $1,e^{-2ma_i}$. The even power removes orientation reversals. Since $a_i>0$, replacing $Z_i$ by $Z_i-s_iI$ for the local fixed polarization diagonalizes the longitudinal block. The transverse orthogonal block is diagonalizable over $\C$. Tensor products therefore supply a complete eigenbasis; the moduli are
\begin{equation}\label{eq:thermalmoduli}
 \exp\left(-m\sum_{i\in A}e_ia_i\right),\qquad e_i\in\{0,1,2\}.
\end{equation}
Exactly the total-degree-one terms form $T_A$. Condition~\eqref{eq:nr} separates their moduli from all other terms, including the identity. Degeneracy \emph{within} $T_A$ does not matter. Complex phases may separate actual eigenvalues when moduli coincide, which is why \eqref{eq:separation} is sharper than \eqref{eq:nr}.

For the band criterion, degree zero gives exponent zero, while degree at least two gives at least $2\min_i a_i>\max_i a_i$. A single noisy cycle has common positive $a_i=a$, so degree alone separates it. The test is sufficient, not necessary: $(1,1,1,23/10)$ satisfies it outside the band, whereas $(1/2,1/2,1/2,1)$ fails by a fast transverse/slow longitudinal equality.

The only peripheral eigenoperator on the noisy register is the identity. Thus the full peripheral algebra is $I_A\otimes\mathcal L(\mathcal H_B)$, and Lemma~\ref{lem:split} applies. Proposition~\ref{prop:planar} on $A$ forces each noisy cycle to be trivial and its transverse orientation positive. This proves necessity of \eqref{eq:thermalcriterion}, using either the direct hypothesis \eqref{eq:separation} or its sufficient test.

For sufficiency set $\gamma_i=-\log\eta_i$. The known local thermal generator is
\begin{equation}\label{eq:thermalgenerator}
 L_i=\gamma_i\frac{1+z_i}{2}\Diss[|0\rangle\langle1|]
 +\gamma_i\frac{1-z_i}{2}\Diss[|1\rangle\langle0|].
\end{equation}
Its rates are nonnegative. At fixed noisy sites it commutes with $-i(\theta_i/2)[Z_i,\cdot]$. Add those terms and any Hamiltonian logarithm of the noiseless register's unitary. The endpoint is the required channel. Singular zero survivals are impossible. This completes the proof.

At $0<\eta<1$ and $|z|<1$, thermal damping has Choi rank four~\cite{khatri2020}; its unnormalized Choi determinant is $[(1-z^2)(1-\eta)^2/4]^2>0$. Thus a product with these conditions everywhere has full Choi rank. The Kraus algebra criterion of the next section is then vacuous, while the transverse obstruction can still apply. Two noisy fixed qubits both decorated by $X$ provide another useful distinction: the combined transverse determinant is positive, but each local determinant is negative, so the separated theorem excludes them.

\section{Resonance and contraction}\label{sec:slowobstruction}
The full transverse sector need not be invariant under every logarithm at resonance. A smaller whole eigenspace can nevertheless carry a useful physical norm. This section proves Theorem~\ref{thm:slowthermal} and Corollary~\ref{cor:resonantray} without a trace substitution on the full transverse compression and without a classification of matrix logarithms.

\begin{figure*}[t]
 \centering\includegraphics[width=0.95\textwidth]{figures/resonance_sector.pdf}
 \caption{The resonant target retains a smaller whole eigenspace. (a) Exact multiplicities of the cube's Pauli eigenvalues for rates $(1,1,1,2)$, obtained by enumerating the 256 words in \eqref{eq:targetweight}. The complete weight-one eigenspace consists of six transverse coordinates. Resonance at weight two does not enlarge it. (b) Selected determinant winding values from \eqref{eq:phasewinding}. The closest value to zero is $-2\pi/3$, at $k=-1$. The analytic integer-lattice argument, not the finite displayed sample, establishes the bound for every branch.}\label{fig:resonance}
\end{figure*}

\begin{lemma}[Norm of independent transverse planes]\label{lem:blocknorm}
For real coefficients $x_i=(u_i,v_i)$ on distinct qubits,
\begin{equation}\label{eq:blocknorm}
 A(x)=\sum_i(u_iX_i+v_iY_i),\qquad
 \norm{A(x)}_\infty=\sum_i\norm{x_i}_{\R^2}.
\end{equation}
A unital positive map preserving this real Hermitian subspace is therefore contractive for the coefficient norm $\norm{x}_{1,2}:=\sum_i\norm{x_i}_{\R^2}$.
\end{lemma}
\begin{proof}
The $i$th local summand is Hermitian, squares to $(u_i^2+v_i^2)I$, and has eigenvalues $\pm\norm{x_i}_{\R^2}$. Distinct factors have tensor-product eigenvectors, so all choices of eigenvalue signs occur simultaneously. The greatest eigenvalue of the sum is the sum of the lengths and the least is its negative. An unused factor only duplicates eigenvalues. For a Hermitian $A$, positivity and unitality preserve the interval $-\norm A_\infty I\le A\le\norm A_\infty I$, proving the contraction assertion. Complete positivity is not needed for this step.
\end{proof}
The subspace in Lemma~\ref{lem:blocknorm} does not contain the identity and is not itself an operator system. Positivity is used on the surrounding matrix algebra. A thermally biased Schr\"odinger channel need not be unital; its Heisenberg adjoint, used here, is unital.

\begin{lemma}[A block-column trace budget]\label{lem:tracebudget}
Let $F$ be a real matrix in $2\times2$ site blocks. If $e^{tF}$ is contractive for $\norm{\cdot}_{1,2}$ for every $t\ge0$, then
\begin{equation}\label{eq:tracebudget}
 -\tr F_{ii}\ \ge\ \sum_{j\ne i}|\tr F_{ji}|
 \quad\text{for each site }i.
\end{equation}
\end{lemma}
\begin{proof}
For a unit vector $x$ supported at site $i$, the right derivative of $\norm{e^{tF}x}_{1,2}$ at zero is
\begin{equation}\label{eq:rightderivative}
 x^{\mathrm T}F_{ii}x+\sum_{j\ne i}\norm{F_{ji}x}_{\R^2}\le0.
\end{equation}
The nonzero source block contributes the usual Euclidean derivative; an initially zero offsite block contributes the norm of its derivative. This elementary logarithmic-norm argument is a specialization of standard contraction theory~\cite{davydov2022}. Apply it to the two coordinate vectors and add. For any real $2\times2$ block $B$,
\[
 \norm{Be_1}_{\R^2}+\norm{Be_2}_{\R^2}
 \ge |B_{11}|+|B_{22}|\ge|\tr B|.
\]
The result follows. In fact contractivity only on these basis vectors is needed. The budget is necessary, not a sufficient contraction test.
\end{proof}

\begin{lemma}[All-branch three-cycle bound]\label{lem:winding}
Let $P$ be a three-cycle permutation matrix and let $F$ be an arbitrary real $6\times6$ matrix such that
\begin{equation}\label{eq:slowendpoint}
 e^F=c(P\otimes I_2),\qquad c=e^{-\gamma/2}>0.
\end{equation}
If $e^{tF}$ is contractive for $\norm{\cdot}_{1,2}$ for all $t\ge0$, then $\gamma\ge\gamma_*$, with $\gamma_*$ as in \eqref{eq:windingthreshold}.
\end{lemma}
\begin{proof}
Every matrix commutes with its exponential. Thus $F$ commutes with $P\otimes I_2$ and has block-circulant form
\[
 F=I\otimes A+P\otimes B+P^2\otimes C
\]
for arbitrary real $2\times2$ blocks. They need not commute with one another. With $\omega=e^{2\pi i/3}$, Fourier transformation of the site index gives
\begin{equation}\label{eq:fourierblocks}
 F_0=A+B+C,\qquad F_1=A+\omega B+\bar\omega C,
\end{equation}
and the conjugate of $F_1$. Reverse routing merely interchanges the complex blocks. Write $a=\tr A$, $b=\tr B$, and $d=\tr C$. The endpoint gives $e^{F_0}=cI_2$ and $e^{F_1}=c\omega I_2$. Taking the determinants of these two $2\times2$ identities and then absolute values gives
\[
 a+b+d=2\log c=-\gamma,\qquad
 a-\tfrac12(b+d)=-\gamma.
\]
Consequently $a=-\gamma$ and $b+d=0$. No full $6\times6$ determinant identity is required.

Keeping the phase of the second determinant gives an integer $k$ with
\begin{equation}\label{eq:phasewinding}
 \Im\tr F_1=\frac{\sqrt3}{2}(b-d)
 =\frac{4\pi}{3}+2\pi k.
\end{equation}
Every value on the right has absolute value at least $2\pi/3$. This smaller bound, attained at $k=-1$, is essential; restricting to the principal branch would not exclude all logarithms. Combining $d=-b$ with Lemma~\ref{lem:tracebudget} yields
\[
 \gamma=-a\ge |b|+|d|=2|b|
 \ge\frac{4\pi}{3\sqrt3}.
\]
The determinant identity holds for arbitrary matrices. There is no assumption of a primary, normal, or bounded-strength logarithm.
\end{proof}

\subsection{The four-qubit resonance}
For the endpoint with integrated population decays $(1,1,1,2)$, no output rotations, zero biases, and routing $(123)$, its cube is diagonal in the Pauli basis. A Pauli string has eigenvalue $e^{-3w/2}$, where
\begin{equation}\label{eq:targetweight}
 w=e_1+e_2+e_3+2e_4,\qquad e_i\in\{0,1,2\}.
\end{equation}
Here identity has degree zero, either transverse Pauli degree one, and the longitudinal Pauli degree two. The weight-one eigenspace is exactly
\[
 T_s=\spanop_\R\{X_1,Y_1,X_2,Y_2,X_3,Y_3\}.
\]
Every logarithm $G$ of the endpoint commutes with its cube and therefore preserves this whole six-dimensional eigenspace. A GKSL embedding would restrict to a real $F=G|_{T_s}$ satisfying \eqref{eq:slowendpoint} with $c=e^{-1/2}$. Its semigroup is contractive by Lemma~\ref{lem:blocknorm}; Lemma~\ref{lem:winding} demands $1\ge\gamma_*>2$, a contradiction.

The next decay shell contains both $X_4$ and the symmetric sum of $Z_1,Z_2,Z_3$. It admits the nonprimary logarithm freedom in Section~\ref{sec:resonance}. That counterexample to full-transverse trace substitution remains intact. The new argument bypasses that compression rather than repairing it.

\subsection{Unequal survivals and arbitrary biases}
\begin{proof}[Proof of Theorem~\ref{thm:slowthermal}]
Split off wholly noiseless cycles using Lemma~\ref{lem:split}. Choose a common multiple $m$ of the remaining cycle lengths. On a site in cycle $C$, the powered endpoint has transverse eigenvalue $e^{-m\gamma_C/2}$ and longitudinal eigenvalue $e^{-m\gamma_C}$. Thermal affine shifts affect the longitudinal eigenvectors, not these eigenvalues: if the powered action is $Z\mapsto qZ+bI$ with $q<1$, replace $Z$ by $Z-b(1-q)^{-1}I$. This gives a complete local eigenbasis and hence a product eigenbasis for the powered endpoint.

Because $C_*$ is uniquely slow, the entire eigenspace at $e^{-m\gamma/2}$ is its six-dimensional transverse span. Every other single-site transverse factor decays faster, and every product of total degree at least two has decay exponent at least $m\gamma$. Thus every logarithm preserves the selected real sector. This remains true at biases $z_i=\pm1$ and when individual survivals on a noisy cycle equal one.

On that sector the endpoint is a positive weighted three-cycle. In the convention $P_{i,i+1}=1$ with indices modulo three, let $a_i>0$ be the weight on $i+1\to i$. Its product is $a_1a_2a_3=c^3$. One normalizer in \eqref{eq:weightednormalizer} is
\[
 (d_1,d_2,d_3)=(1,c/a_1,c^2/(a_1a_2)).
\]
Write the hypothetical restricted generator as $F=D\widetilde FD^{-1}$, with $\widetilde F=I\otimes A+P\otimes B+P^2\otimes C$. The actual exponential of $\widetilde F$ is $c(P\otimes I_2)$. Lemma~\ref{lem:winding}'s determinant calculation, without its contraction premise, gives
\[
 \tr A=-\gamma,\qquad\tr C=-\tr B,\qquad|\tr B|\ge\kappa.
\]
The similarity need not preserve the block norm. Apply Lemma~\ref{lem:tracebudget} directly to the physical $F$. In each column $i$, the two offdiagonal blocks are positive ratios $d_j/d_i$ times $B$ or $C$. Keeping that individual column yields
\begin{equation}\label{eq:individualbudget}
 \gamma\ge |\tr B|\sum_{j\ne i}\frac{d_j}{d_i}
 \ge\kappa\left(\frac{d_1+d_2+d_3}{d_i}-1\right).
\end{equation}
Choose a site attaining the minimum $d_i$. This proves \eqref{eq:columnthreshold}; the ratio of the sum to the minimum is at least three, giving \eqref{eq:windingthreshold}. Summing all column budgets and using arithmetic--geometric mean on the cyclic ratios gives only this latter uniform bound and loses the imbalance information.
\end{proof}

\subsection{A full-rank family at every damping}
\begin{proof}[Proof of Corollary~\ref{cor:resonantray}]
The first three mean population decays equal $\gamma$, whereas the fixed fourth cycle has mean $2\gamma$. For the Heisenberg edge convention above,
\[
 a=(e^{-\gamma/6},e^{-\gamma/6},e^{-7\gamma/6}),\quad
 d=(1,e^{-\gamma/3},e^{-2\gamma/3}).
\]
Since $\gamma>0$, the third column in \eqref{eq:individualbudget} gives the necessary inequality
\begin{equation}\label{eq:raycontradiction}
 \gamma\ge\kappa(e^{2\gamma/3}+e^{\gamma/3})
 \ge\kappa(2+\gamma)>\gamma.
\end{equation}
Here $e^x\ge1+x$ and $\kappa>1$. This contradiction holds at every positive damping, with no large-$\gamma$ extrapolation from finite tests.

The centered slow-cycle longitudinal weighted cycle has a phase-zero eigenvalue $e^{-\gamma}$. The fourth-site transverse plane has the same endpoint eigenvalue $e^{-\gamma}$. Thus a longitudinal vector outside the full transverse sector shares an eigenvalue with that sector, and the collision persists in every endpoint power. At zero bias, the cube still has weights \eqref{eq:targetweight} and eigenvalues $e^{-3\gamma w/2}$, so its entire weight-one sector remains exactly six-dimensional. Centering gives the same isolation at arbitrary biases. Finally, every local decay in \eqref{eq:positiveray} is strictly positive. At interior biases each local thermal Choi matrix has full rank, and the tensor product and subsequent unitary routing preserve full rank. The Kraus-support criterion is therefore vacuous on this interior-bias ray.
\end{proof}

Strict inequality between noisy cycle means is essential for this sector argument. A second cycle tied at the minimum can enlarge the slow eigenspace, and a logarithm can mix the selected coordinates with it. No conclusion about tied slow cycles, arbitrary output-only rotations, or sufficiency above the necessary bounds follows from this proof. A contractive logarithm on a six-dimensional coefficient space would also not by itself extend to a positive semigroup on the full matrix algebra.

\section{Kraus support and finite-level loss}\label{sec:support}
For a channel $\Phi$, let $\K(\Phi)$ be the complex linear span of its Kraus operators. Vectorization identifies it with the support of its Choi matrix, so it is representation independent. No adjoints are added: this need not be a $*$-algebra. For a unital associative algebra $\A\subseteq M_D(\C)$ define
\[
 N(\A)=\{W\in GL(D,\C):W\A W^{-1}=\A\},
\]
and let $N(\A)^0$ be its identity component in the ordinary topology.

\begin{proposition}[Necessary endpoint normalizer criterion]\label{prop:normalizer}
If $\Phi=e^L$ for a finite-dimensional GKSL generator, $\K(\Phi)$ contains an invertible element. For every such element $K_0$,
\begin{equation}\label{eq:normalizer}
 \A_\Phi:=K_0^{-1}\K(\Phi)\text{ is a unital algebra},
 \qquad K_0\in N(\A_\Phi)^0.
\end{equation}
The normalized algebra is independent of the invertible representative. The conditions are necessary, not sufficient; for full Choi rank they are vacuous.
\end{proposition}
\begin{proof}
Write
\begin{equation}
 L(\rho)=B\rho+\rho B^\dagger+\sum_\alpha J_\alpha\rho J_\alpha^\dagger,
 \quad B=-iH-\tfrac12\sum_\alpha J_\alpha^\dagger J_\alpha.
\end{equation}
The support characterization of Fagnola and Rebolledo~\cite[Theorems 6--7]{fagnolarebolledo2015}, applied to the amplified semigroup and a maximally entangled vector, gives for every fixed $t>0$
\begin{equation}\label{eq:support}
 \begin{gathered}
 \K(e^{tL})=e^{tB}\A,\qquad [B,\A]\subseteq\A,\\
 \A=\alg\{I,\ad_B^r(J_\alpha):r\ge0\}.
 \end{gathered}
\end{equation}
Here is the finite-dimensional argument, to make the fixed-time step explicit. The trajectory expansion includes $e^{tB}$ and
\begin{equation}\label{eq:trajectory}
 e^{(t-s_r)B}J_{\alpha_r}e^{(s_r-s_{r-1})B}\cdots
 J_{\alpha_1}e^{s_1B}
\end{equation}
for every length $r$ and $0<s_1<\cdots<s_r<t$. All trajectory Choi terms are positive. A vector in the Choi kernel therefore annihilates each trajectory, first almost everywhere and then everywhere by continuity. Left multiplication by $e^{-tB}$ converts the trajectories to products of $e^{-sB}Je^{sB}$. A linear functional annihilating these analytic products on an open time simplex annihilates their analytic continuation and all partial derivatives at zero. Those derivatives are exactly products of iterated drift commutators. Conversely, each analytic factor is in the finite-dimensional algebra generated by these derivatives. Taking annihilators proves the span equality in \eqref{eq:support}; the drift commutator preserves its generators and satisfies Leibniz's rule, proving the second assertion. No faithful invariant state is used, and positive time places no cap on trajectory length.

Take $V=e^B$. Then $V\in\K(\Phi)$ is invertible and every invertible $K_0$ is $Va$ for some invertible $a\in\A$. Cayley--Hamilton puts $a^{-1}$ in $\A$, so $K_0^{-1}\K(\Phi)=a^{-1}\A=\A$. Conjugation by $e^{sB}$ preserves $\A$ for every real $s$ and connects $I$ to $V$. Also $a$ has a logarithm polynomial in $a$: choose logarithms at its nonzero eigenvalues and use Hermite interpolation for the necessary Jordan derivatives. That logarithm belongs to $\A$, so its exponential path connects $I$ to $a$ inside the unit group of $\A$. Algebra units normalize $\A$. Concatenating paths gives $Va\in N(\A)^0$. When $\K(\Phi)=M_D$, the normalized algebra is $M_D$ and $GL(D,\C)$ is connected, so the test carries no information.
\end{proof}
This endpoint formulation is a deduction from support theory, not a new trajectory-support theorem or a general efficient embedding algorithm.

\subsection{The loss algebra and its discrete labels}
\begin{proof}[Proof of Theorem~\ref{thm:loss}]
Assume all survivals are positive and put $S=\{i:\eta_i<1\}$. Let $D_\eta=\bigotimes_i\eta_i^{n_i/2}$ and $K_0=UD_\eta$. The product Kraus formula immediately gives
\begin{equation}\label{eq:lossalgebra}
 \begin{aligned}
 K_0^{-1}\K(\Phi)&=\A_S=\spanop\{\prod_{i\in S}a_i^{k_i}:0\le k_i<d\}\\
 &\simeq\C[x_i:i\in S]/(x_i^d:i\in S).
 \end{aligned}
\end{equation}
The monomials are independent and the algebra acts identically on every complementary factor. Its maximal ideal $\mathfrak m$ is the span of nonconstant monomials; $\mathfrak m/\mathfrak m^2$ has basis $[a_i]$, $i\in S$.

If there is an embedding, Proposition~\ref{prop:normalizer} says that $K_0$ normalizes $\A_S$. But
\begin{equation}\label{eq:normalaction}
 K_0a_iK_0^{-1}=\eta_i^{-1/2}
 (V_{\pi(i)}aV_{\pi(i)}^\dagger)_{\pi(i)}.
\end{equation}
If $\pi(i)\notin S$, this nonzero traceless matrix acts on a factor on which $\A_S$ acts as identity, a contradiction. Hence $\pi(S)=S$. For $j=\pi(i)\in S$, the one-site intersection of $\A_S$ is $\C[a_j]$. Thus $V_jaV_j^\dagger=f(a)$, with zero constant coefficient. Nilpotency index $d$ forces the coefficient of $a$ to be nonzero: if its lowest power were at least two, the index would be smaller than $d$.

Writing $f(a)=a g(a)$ with $g(a)$ invertible shows $\ker f(a)^r=\ker a^r$ for each $r$. Therefore $V_j$ preserves the complete flag of initial number-basis subspaces. A unitary preserving this flag is diagonal. Its conjugate of $a$ occupies only the first superdiagonal, so the higher powers in $f$ vanish. Equality of its first-superdiagonal ratios then forces consecutive phases to differ by a constant. Thus $V_j=e^{i\phi_j}e^{-i\theta_jn}$, and \eqref{eq:normalaction} induces a nonzero scalar times the permutation on $\mathfrak m/\mathfrak m^2$.

The obstruction to such a permutation lying in the connected action is an instance of the monomial-algebra component theory of D\'iaz et al.~\cite[Lemma 4.17, Proposition 4.18, and Theorem 4.21, v3]{diaz2026}. The required specialization has a short proof. For any derivation $\delta$ of \eqref{eq:lossalgebra},
\begin{equation}\label{eq:derivation}
 0=\delta(x_i^d)=d\,x_i^{d-1}\delta(x_i).
\end{equation}
The coefficient of $x_i^{d-1}$ kills the constant term of $\delta(x_i)$; that of $x_i^{d-1}x_j$ kills the linear $x_j$ term for $j\ne i$. Higher-degree terms cannot contribute to either monomial. Thus $\delta(x_i)=c_ix_i$ modulo $\mathfrak m^2$.

For a hypothetical embedding, \eqref{eq:support} identifies its drift algebra with $\A_S$. The derivation $\ad_B$ therefore induces a diagonal action on $\mathfrak m/\mathfrak m^2$, and conjugation by $e^B$ induces an invertible diagonal action. Since $K_0=e^Bb$ for a unit $b\in\A_S$, and $\A_S$ is commutative, conjugation by $b$ is the identity. Equation~\eqref{eq:normalaction} must be diagonal, forcing $\pi(i)=i$ for every $i\in S$. No restriction on the drift's interactions with noiseless factors was assumed.

Conversely, if \eqref{eq:losscriterion} holds, use on each noisy fixed site
\begin{equation}\label{eq:lossgenerator}
 L_i=-i\theta_i[n_i,\cdot]+(-\log\eta_i)\Diss[a_i].
\end{equation}
The two terms commute because number phases multiply $a_i$ by a scalar phase. Add a Hamiltonian logarithm of the unitary on the noiseless register. The disjoint sum realizes \eqref{eq:endpoint}. Zero survival is singular and cannot occur at finite time.
\end{proof}

For qubits the harmonic phase restriction is simply diagonality. For a noisy qutrit it excludes, for example, $\diag(1,e^{i\alpha},e^{4i\alpha})$ whenever $2\alpha\notin2\pi\mathbb Z$. This is a single-site restriction as well as a routing obstruction. The algebraic contrast between independent-power truncations and total-degree truncations already appears in Ref.~\cite[Examples 4.24--4.25, v3]{diaz2026}; the next section gives its physical boundary control.

\section{Transport budgets and robustness}\label{sec:quantitative}
Trace saturation is an exact statement. Away from saturation it also bounds transport, provided the relevant sector is genuinely closed. We record a nonunital transverse bound and distinguish it from a finite-error ball with a generator cap.

\begin{proposition}[Transverse transport under exact closure]\label{prop:transport}
Let $N\ge2$, $G(T)\subseteq T$, and suppose the Schr\"odinger semigroup has stationary state
\[
 \sigma=\bigotimes_i(I+s_iZ_i)/2,\qquad |s_i|\le1.
\]
Set $S=-4^{-N}\Tr G$ and $\xi=\xi(G)$. Then, with $K_N=2\sqrt{N(N-1)}$,
\begin{equation}\label{eq:transport}
 t:=\max_{i\ne j}\norm{P_j e^G P_i}_{2\to2}
 \le K_N(4\sqrt{S\xi}+2\xi).
\end{equation}
Equivalently,
\begin{equation}
 \xi\ge\left(\sqrt{S+\frac{t}{2K_N}}-\sqrt S\right)^2.
\end{equation}
\end{proposition}
\begin{proof}
Split $J_\alpha=l_\alpha+h_\alpha$ into its single-site $X/Y$ part and its orthogonal remainder. Lemma~\ref{lem:transverse} gives $\sum_\alpha\norm{h_\alpha}_2^2\le\xi$ and $\sum_\alpha\norm{l_\alpha}_2^2\le S$. The Hamiltonian and $\Diss[l_\alpha]^\dagger$ have zero offsite transverse entries. For unitary Pauli inputs and outputs, applying normalized Hilbert--Schmidt Cauchy--Schwarz separately to the sandwich and anticommutator terms gives each remaining entry the bound
\[
 \sum_\alpha(4\norm{l_\alpha}_2\norm{h_\alpha}_2
       +2\norm{h_\alpha}_2^2)
 \le4\sqrt{S\xi}+2\xi.
\]
There are $4N(N-1)$ such entries. If $F=G|_T$ and $F_0$ retains its onsite $2\times2$ blocks, the Frobenius bound gives
\begin{equation}\label{eq:generatortransport}
 \norm{F-F_0}_{2\to2}\le K_N(4\sqrt{S\xi}+2\xi).
\end{equation}
For a \emph{real Hermitian} $A=\sum_i(x_iX_i+y_iY_i)$, product structure and $XY+YX=0$ imply
\begin{equation}\label{eq:covariance}
 \tr(\sigma A^2)=\sum_i(x_i^2+y_i^2).
\end{equation}
Schwarz for the unital CP map $e^{uG}$ and stationarity of $\sigma$ show that this quantity cannot increase. Closure makes $e^{uF}$ a real Euclidean contraction. Thus $F$ is dissipative, as is its block diagonal compression $F_0$. Their exponentials contract and Duhamel's formula yields $\norm{e^F-e^{F_0}}\le\norm{F-F_0}$. The latter exponential has no offsite blocks. Real matrices have the same real and complex Euclidean operator norm, proving \eqref{eq:transport}. No faithful state or full-space Hilbert--Schmidt contraction is needed.
\end{proof}

The real-Hermitian qualification in \eqref{eq:covariance} matters: complex $X/Y$ covariance entries need not vanish. If the endpoint has a unique stationary diagonal product state, every embedding fixes it. Indeed, $L(\sigma)$ belongs to the endpoint fixed space by commutation and has zero trace. With spectral separation, $S$ and $\xi$ can then be replaced by \eqref{eq:endpointdefects}. This applies to the noisy thermal register; $E_A^m$ has a unique stationary product state, and commutation makes it fixed by $E_A$ too.

The square root in \eqref{eq:transport} cannot generally be replaced by a linear dependence. On two qubits take real $a,b>0$ and
\begin{equation}\label{eq:sharpness}
 J_1=aX_1+ibZ_1Y_2,\qquad
 J_2=aX_2-ibY_1Z_2,
\end{equation}
with $H=0$. Put $\lambda=2(a^2+b^2)$. Direct Pauli multiplication gives
\begin{equation}
 \begin{aligned}
 G(X_i)&=-4b^2X_i,\\
 G(Y_1)&=-\lambda Y_1-4abY_2,\\
 G(Y_2)&=-\lambda Y_2+4abY_1.
 \end{aligned}
\end{equation}
This proves transverse closure. Exponentiating the displayed real rotation block gives
\begin{equation}\label{eq:sharpnessvalues}
 \xi=4b^2,\qquad
 t=e^{-2(a^2+b^2)}|\sin(4ab)|.
\end{equation}
At fixed $a$, $t/\sqrt\xi\to2a e^{-2a^2}>0$. The unitality defects of the two jumps cancel, so $\sigma=I/4$ is stationary. This is a sharpness example for the exponent, not a complete router or a saturation of the constants. It is an axis relabeling of the corresponding two-shell example, not a distinct construction. Figure~\ref{fig:sharpness} shows the exact formula.

\begin{figure}[tb]
 \centering\includegraphics[width=\columnwidth]{figures/transport_scaling.pdf}
 \caption{Exact two-qubit transfer in \eqref{eq:sharpness}, with $a=1$ and $10^{-4}\le b\le0.3$. The upper panel compares \eqref{eq:sharpnessvalues} (solid) with $2e^{-2}\sqrt\xi$ (dashed). The lower panel shows their ratio, which tends to one as $b\to0$. The plot is generated from the displayed formulas, not a fitted law or an optimized routing distance.}\label{fig:sharpness}
\end{figure}

For the full one-body sector $W_1$ and a bistochastic semigroup, the same proof using \eqref{eq:shell} gives
\begin{equation}\label{eq:shelltransport}
 t_1\le3\sqrt{N(N-1)}\left(\sqrt{S_1\Delta}+\frac\Delta8\right),
 \qquad S_1=-\tau_1/4,
\end{equation}
assuming $G(W_1)\subseteq W_1$. Here the higher-body coefficient mass is at most $\Delta/16$, and the number of offsite entries is $9N(N-1)$. Bistochasticity supplies Hilbert--Schmidt contraction. Approximate endpoint unitality is not a substitute for this generator-class condition.

\subsection{Qualitative and capped error guarantees}
Established infinite-divisibility theory already gives a qualitative uncapped separation. If autonomous channels $E_n=e^{L_n}$ converge to an invertible $E$, fix any positive integer $k$. Compactness of the fixed-dimensional CPTP set supplies a convergent subsequence of $e^{L_n/k}$; its limit is a CPTP $k$th root of $E$. Thus $E$ has roots of every order. Denisov's finite-dimensional representation~\cite[Corollary 4]{denisov1988russian}, in the full-matrix formulation stated by Wolf and Cirac~\cite[Section V]{wolfcirac2008}, is $E=Qe^L$ with $Q$ an idempotent channel and $L$ GKSL~\cite{denisov1989}. Invertibility forces $Q=I$. Autonomous channels are therefore closed relative to invertible channels. Each fixed invertible endpoint excluded above has positive distance from the autonomous set in every finite-dimensional norm. This is a corollary of prior theory; it gives no usable explicit radius.

Appendix~\ref{app:cap} supplies an explicit but conservative radius around a homogeneous noisy depolarizing router under $\norm G_{2\to2}\le M$. That result permits arbitrary perturbations of the endpoint and does not assume exact sector closure. Its unrestricted-GKSL constants contain $e^M$; its improved constants require a known bistochastic generator. Neither the cap bound nor \eqref{eq:transport} is a low-cost tomography guarantee.

\section{Boundary controls and unresolved cases}\label{sec:boundaries}
The following examples separate the full-input classifications from statements about compressed generators, resonant logarithms, restricted inputs, and discrete roots.

\subsection{Zero defect does not imply closure}\label{sec:swap}
On two qubits take the Hamiltonian Heisenberg generator
\[
 G=i[(\pi/2)\,\mathrm{SWAP},\cdot].
\]
It has no jumps, so $\xi(G)=0$. Its offsite one-body compression is zero by cyclicity, but $G$ sends transverse one-body operators into two-body operators. Direct Pauli multiplication gives transverse leakage norm $\pi$, while $e^G$ transfers a transverse plane completely to the other site. Thus endpoint invariance and vanishing defect do not justify exponentiating a compression. This is why Lemma~\ref{lem:closure} precedes every endpoint trace substitution.

\subsection{A resonant family of real logarithms}\label{sec:resonance}
Consider a three-cycle on sites $1,2,3$ and a fixed fourth qubit. Set all biases and rotations to zero, with thermal damping rates $\gamma=(1,1,1,2)$. The mean transverse rates are $(1/2,1/2,1/2,1)$, so \eqref{eq:nr} fails. In normalized Pauli coordinates let $O$ be the $256\times256$ real routing matrix and $W$ the diagonal product decay-rate matrix. They commute, $O^3=I$, and
\begin{equation}\label{eq:resbase}
 \begin{gathered}
 K_{\mathrm{route}}=\frac{2\pi}{3\sqrt3}(O-O^2),\\
 G_{\mathrm{base}}=-W+K_{\mathrm{route}},\qquad e^{G_{\mathrm{base}}}=E.
 \end{gathered}
\end{equation}
The Hermitian orthonormal operators
\[
 A=X_4,\qquad B=(Z_1+Z_2+Z_3)/\sqrt3
\]
both have endpoint eigenvalue $e^{-1}$, and $G_{\mathrm{base}}=-I$ on their span. With $V$ the matrix of these two columns, define for $u\in\R$
\begin{equation}\label{eq:resblock}
 K(u)=2\pi\begin{pmatrix}u&-(1+u^2)\\1&-u\end{pmatrix},
 \qquad G(u)=G_{\mathrm{base}}+VK(u)V^{\mathrm T}.
\end{equation}
Since $K(u)^2=-(2\pi)^2I$, $e^{K(u)}=I$. The added block commutes with $G_{\mathrm{base}}$, so $e^{G(u)}=E$ for all $u$. These are real, Hermiticity-, identity-, and trace-preserving logarithms. Only $A$ lies in $T$, hence
\begin{equation}\label{eq:restrace}
 \begin{gathered}
 \Tr(P_TG(u)P_T)=\Tr(P_TG_{\mathrm{base}}P_T)+2\pi u,\\
 \xi(G(u))=-\pi u.
 \end{gathered}
\end{equation}
The endpoint therefore does not determine the transverse compression trace when the sector is not spectrally separated.

This construction is a counterexample to a proof shortcut, not a GKSL embedding. At $u>0$, the negative defect itself excludes GKSL form. The supplied full-channel conditional-Choi checks at $u=\pm0.4$ both fail positivity. Those finite tests alone do not settle the endpoint. Theorem~\ref{thm:slowthermal} now excludes every GKSL logarithm by preserving the smaller slow sector and applying its contraction budget. The family remains a valid counterexample to the full-transverse trace substitution; no physical realization is asserted for it. Continuous nonprimary logarithm freedom is standard~\cite{davalos2019,higham2008}; the example exposes where it enters this particular argument. Continuity from generic excluded parameters is also insufficient to settle a limiting resonant point.

\subsection{Exact routing on a restricted input space}\label{sec:restricted}
Let all finite-level loss survivals be equal to $\eta\in(0,1)$ and set $V_i=I$. Choose a Hermitian one-particle matrix $h$ with $e^{-ih}=P_\pi$ and define on the same finite tensor product
\begin{equation}\label{eq:restricted}
 H_d=\sum_{ij}h_{ij}a_i^\dagger a_j,\qquad
 L_d=-i[H_d,\cdot]+(-\log\eta)\sum_i\Diss[a_i].
\end{equation}
Let $\mathcal C_M$ contain number states of total excitation at most $M\le d-1$. Then for every operator supported on $\mathcal C_M$,
\begin{equation}\label{eq:restrictedequality}
 e^{L_d}(\rho)=(\Ad_{U_\pi}\circ\A_\eta^{\otimes N})(\rho).
\end{equation}
To prove it, hopping conserves total excitation and loss decreases it. On $\mathcal C_M$ no hopping can reach a local occupation $d$, so the finite operators agree with their bosonic counterparts. Uniform loss commutes with every passive mode transformation, the established optical covariance~\cite[Section II.C]{oszmaniec2018}. On the bosonic space a passive unitary mixes the annihilation operators by a unitary matrix, which leaves their summed dissipator unchanged. This superoperator identity also includes operators between different total-number sectors. The loss generator therefore commutes with the hopping generator, and the hopping endpoint is the required mode permutation. Restriction proves \eqref{eq:restrictedequality}, including off-diagonal coherences and extensions by an untouched reference.

The finite identity $[a,a^\dagger]=I-d|d-1\rangle\langle d-1|$ prevents extrapolation to the full tensor product. Tests on $\mathcal C_{d-1}$, whose dimension is $\binom{N+d-1}{N}$, cannot distinguish the two channels there. The discrepancy of this particular generator outside the code is not an optimized distance against all generators.

\subsection{Large discrete roots are compatible with exclusion}
For uniform depolarization or uniform finite-level loss without decorations, let the permutation have order $m$. If $\gcd(k,m)=1$, choose $r$ with $rk\equiv1\pmod m$. Then
\begin{equation}\label{eq:coprimeroot}
 R_k=\Ad_{U_{\pi^r}}\circ C_{p^{1/k}}^{\otimes N},
 \qquad R_k^k=\Phi,
\end{equation}
where $C_p$ denotes either local semigroup family and $p$ its survival parameter. Covariance of identical local channels under permutations proves the equality. Every $R_k$ is CPTP, and admissible $k$ are arbitrarily large. This does not supply roots of \emph{every} order and therefore does not imply infinite divisibility~\cite{bhat2020}.

There is also no fixed small root order that works uniformly as the noise parameter varies. For a three-cycle of uniformly depolarized qubits, let $O_3$ be its $64\times64$ routing matrix and $W_{\rm wt}$ its Pauli-weight matrix. Instantiate the routing-logarithm formula in \eqref{eq:resbase} as $K_{\mathrm{route}}^{(3)}=2\pi(O_3-O_3^2)/(3\sqrt3)$. The analytic powers
\[
 R_t=e^{tK_{\mathrm{route}}^{(3)}}p^{tW_{\rm wt}}
\]
have endpoint $R_1=E$ and are Hermiticity preserving, unital, and trace preserving. On Hilbert dimension $D$, all nonidentity singular values are at most $p^t$. If $J$ is the normalized Choi matrix and $\Omega$ complete depolarization, reshuffling gives
\[
 \norm{J(R_t-\Omega)}_\infty
 \le\norm{J(R_t-\Omega)}_F
 \le D^{-1}\sqrt{D^2-1}\,p^t.
\]
Since $J(\Omega)=I/D^2$, $R_t$ is CPTP whenever $p^t\le c_D:=1/(D\sqrt{D^2-1})$. Choosing $p\le c_D^M$ provides CPTP roots of all orders $2\le k\le M$, although the endpoint remains excluded by Theorem~\ref{thm:depol}. This elementary interior-of-the-CP-cone construction is a control on finite-root heuristics, not a new general divisibility theorem.

\subsection{What remains open here}
Thermal resonances outside both Theorems~\ref{thm:thermal} and~\ref{thm:slowthermal}, including tied slow cycle means and parameters not excluded by the weighted column bound, arbitrary output-only thermal tilts, general anisotropic product noise at resonance, useful uncapped explicit error radii, and scalable certification from restricted observations remain unclassified. Full-rank perturbations destroy the exact Kraus-support witness, though prior infinite-divisibility theory still ensures qualitative separation near each fixed invertible excluded endpoint. Correlated \emph{global} depolarization also gives a positive control: it commutes with any Hamiltonian logarithm of a unitary router and can be combined with it autonomously. The exclusions concern independent local noise and exact full-input endpoints, not transport in all noisy systems.

\section{Verification and availability}\label{sec:verification}
The physical results have analytic proofs above. Finite diagnostics, formal theorems, and independent model-assisted criticism provide different checks and are recorded separately.

The inherited computational supplement checks trace identities with complex jumps, support retention, decorated cycle powers, allowed endpoints, Kraus-space spans, thermal spectra, transport, finite roots, and resonant logarithms. Exact rational tests cover Pauli signs and the finite-difference identity in Appendix~\ref{app:inversion}. The new resonance diagnostics enumerate the target's complete Pauli spectrum, test the physical norm identity, explore nonprimary Fourier branches, and check weighted budgets. An independently written test suite also includes biased and unequal-rate endpoints and controls breaking the slow-sector, norm, and winding hypotheses. Floating-point residuals can reveal errors; they are neither interval certificates nor all-logarithm proofs. The universal conclusion comes from the analytic argument.

The earlier Lean supplement retains 17 named finite or conditional theorems in seven positive modules: finite Pauli signs, nonnegative-mass saturation, assumed trace-normalization identities, selected nonresonance tests, a scalar rate band, entrywise Sylvester implications, and the polynomial square of the nonprimary block. The expanded supplement develops actual matrix-semigroup ingredients rather than replacing the physical argument by assumed trace data. In particular, it proves the complex $2\times2$ determinant/exponential identity by differentiation and a scalar differential equation; derives the integer winding bound; obtains block-circulant and Fourier exponential identities from a genuine real six-dimensional exponential endpoint; and derives the trace budget from right-hand limits of the actual exponential under basis-vector contractivity.

A separate spectral chain defines the concrete $256\times256$ routed Pauli-coordinate endpoint, proves its diagonal cube, identifies the entire weight-one shell, and constructs an explicit six-dimensional coordinate submodule. Every logarithm and its full exponential path preserve this submodule. Exponentiation is proved to commute with the closed-coordinate restriction, and the pieces join to an impossibility theorem for the concrete endpoint with the restricted contractivity premise explicit. The physical norm bridge also uses actual matrices: it proves the operator-norm identity for the three transverse Pauli planes on the full $16$-dimensional four-qubit Hilbert space, including the unused fourth factor, and proves C*-norm contraction for genuine unital positive maps. These blocks join to the coordinate obstruction with only the explicit coordinate-to-operator semigroup action identity retained. Weighted-cycle theorems additionally derive individual positive-ratio column budgets and transport the actual exponential under diagonal similarity. An explicit positive-edge normalizer connects those bounds to unequal local rates. The full-rank ray has its own concrete $256$-coordinate zero-bias endpoint, whole slow-shell closure, actual exponential restriction, and joined contradiction for every $\gamma>0$. The final supplement ledger lists the remaining physical identifications.

Every accepted Lean theorem is rebuilt with a pinned Lean/Mathlib toolchain and audited for axioms. The accepted proofs use only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with no \texttt{sorryAx}, added axiom, or \texttt{native\_decide}. Deliberately false controls and exact counterexamples test signs, closure at a tied eigenvalue, and phase orientation. The audit concerns the actual theorem statements, including their premises; theorem counts alone do not measure physical coverage. The full GKSL-to-Pauli representation, general noisy-cycle spectral decomposition, noiseless-factor splitting, Kraus-support theorem, and arbitrary-dimension classifications are not claimed fully formalized.

The research archive contains editable manuscript sources, bibliography, figures, numerical checks, formal sources and logs, claim-to-source mapping, reproduction instructions, and checksums. The source ledger distinguishes inspected primary versions and passages from inaccessible full texts. The new contraction-theory comparison uses the inspected v4 preprint of Ref.~\cite{davydov2022}. No exhaustive priority search, public repository identifier, or archival DOI is claimed for this manuscript. The accompanying review records identify the frozen inputs to model-assisted criticism; this process is not external human peer review.

\paragraph{Lean coverage update.} Subsequent local Lean checks verify five statements for Theorem~4 and Corollary~5. They cover the physical weighted-winding normalizer and bounds, the obstruction to autonomous embedding, the full-rank positive-rate case, and the transverse restriction and quotient collision. The separate sector-retention results are outside this selection. These checks were performed locally. No hosted verification is claimed for this coverage update.

\paragraph{Author and AI contributions.}
Mark Gladden directed and orchestrated the research through EQP AI. OpenAI models contributed to hypotheses, derivations, computations, literature analysis, criticism, formal proofs, and manuscript preparation. These contributions do not establish independent human verification of every proof or complete formal certification. Scientific responsibility and submission decisions remain with the author.

\section{Conclusion}
Independent local noise constrains exact autonomous routing through more than one endpoint structure. Trace saturation on a separated sector and the connected normalizer of a loss algebra give the stated depolarization and finite-level loss classifications. Thermal damping admits the transverse trace classification under its separation hypothesis. Beyond that domain, a uniquely slow three-cycle exposes a different constraint: unital positivity controls a sum-of-Euclidean-norms geometry, while Fourier determinant winding forces a nonzero column budget. Unequal site weights amplify that requirement. The resulting bound excludes all logarithms of the nominated resonant endpoint and of a strictly positive-rate, full-rank resonant ray at every damping. Tied slow cycles, general rotations, and the optimal damping boundary remain open here.

\appendix
\section{Finite-level loss conventions}\label{app:lossconventions}
The local Kraus formula \eqref{eq:losskraus} acts on matrix units as
\begin{equation}
 \begin{aligned}
 \A_\eta(|r\rangle\langle s|)
 &=\sum_{k=0}^{\min(r,s)}\sqrt{\binom rk\binom sk}\,
       (1-\eta)^k\eta^{(r+s)/2-k}\\
 &\hspace{5em}\times|r-k\rangle\langle s-k|.
 \end{aligned}
\end{equation}
For $r=s$, the sum of its diagonal coefficients is
$\sum_{k=0}^r\binom rk(1-\eta)^k\eta^{r-k}=1$.
For $r\ne s$, all terms remain off diagonal. This verifies trace preservation directly. With $\eta=e^{-\gamma t}$, differentiating these coefficients gives the matrix-unit evolution generated by
\[
 \Diss[a](|r\rangle\langle s|)
 =\sqrt{rs}\,|r-1\rangle\langle s-1|
 -\tfrac{r+s}{2}|r\rangle\langle s|,
\]
where the lowering term vanishes if either index is zero. The initial map at $t=0$ is the identity; uniqueness of the finite linear differential equation proves \eqref{eq:losslocal}. This calculation fixes the survival/coherence convention and establishes the local generator used in the constructive direction.

\section{Support-resolved trace inversion}\label{app:inversion}
For qubits let $V_S$ contain strings with support exactly $S$, set $t_S=\Tr(P_SGP_S)$, and put $t_\varnothing=0$. Define the coefficient mass over supports containing a nonempty $A$ by
\[
 r_A=\sum_{\alpha,\,\supp Q\supseteq A}|j_{\alpha Q}|^2.
\]
Then
\begin{equation}\label{eq:inversion}
 r_A=\left(\frac34\right)^{|A|}
 \sum_{S\subseteq A}(-1)^{|S|}\frac{t_S}{3^{|S|}}\ge0.
\end{equation}
For a fixed Pauli label $Q$, summing commutation signs over $V_S$ gives $3^{|S|}(-1/3)^{|\supp Q\cap S|}$. Thus the finite difference of its normalized generator coefficient is
\begin{equation}\label{eq:fdpositive}
 \begin{aligned}
 &\sum_{S\subseteq A}(-1)^{|S|}
 [(-1/3)^{|\supp Q\cap S|}-1]\\
 &\hspace{1em}=\begin{cases}
 (4/3)^{|A|},&A\subseteq\supp Q,\\
 0,&\text{otherwise}.
 \end{cases}
 \end{aligned}
\end{equation}
Indeed the constant sums to zero, and the remaining sum factors into $1-(-1/3)=4/3$ at sites in the support and $1-1=0$ otherwise. This proves \eqref{eq:inversion}. In particular
\begin{equation}
 t_{\{i,j\}}-3(t_{\{i\}}+t_{\{j\}})=16r_{\{i,j\}}\ge0.
\end{equation}
The sign in \eqref{eq:fdpositive} is positive. An explanatory sentence in an earlier research note had the opposite sign; its displayed inversion formula and implementation were already correct. The preserved sources are unchanged. This is Boolean inversion applied to compression traces, not a new inversion principle. These traces cannot be replaced by endpoint compression log determinants unless the relevant subspaces are generator invariant.

\section{Separated affine one-body extension}\label{app:affine}
A supplementary exclusion applies to routed products of qubit CPTP maps whose Bloch linear blocks have singular values in $[a,b]$, where $0<a\le b<1$ and $b^2<a$. In a Heisenberg weight ordering the endpoint is triangular, with invariant filtration through each weight. Its degree-$w$ quotient is a block permutation of products of local Bloch blocks and has singular values in $[a^w,b^w]$. For any eigenvalue $\lambda$ of an invertible matrix, its magnitude lies between the minimum and maximum singular values, so degree-one eigenvalue moduli are in $[a,b]$ and all higher-degree moduli are at most $b^2<a$. The identity has modulus one.

Lemma~\ref{lem:closure} therefore preserves $W_0\oplus W_1$, not necessarily $W_1$. Put $q=\sum_i\log|\det A_i|$ for the local Bloch blocks. Since $G(I)=0$, the trace of the one-body compression is $q$, while $\Tr G=4^{N-1}q$. Combining the general identities $\tau_1=-4\sum_k kR_k$ and $\Tr G=-4^N\sum_kR_k$ forces $\sum_k(k-1)R_k=0$. All jumps are one-body sums. Lemma~\ref{lem:retention} makes the induced generator on $(W_0\oplus W_1)/W_0$ block diagonal by site, which is incompatible with nontrivial routing of invertible Bloch blocks. Identity-valued affine leakage does not transport a traceless quotient operator. This is a separated-product result only, not an extension to arbitrary resonant nonunital channels.

\section{An explicit generator-capped radius}\label{app:cap}
Let $E_0$ be a nontrivial homogeneous depolarizing qubit router with parameter $0<p<1$, and suppose a candidate satisfies
\begin{equation}\label{eq:capassume}
 E=e^G,\qquad\norm{E-E_0}_{2\to2}\le\varepsilon,
 \qquad\norm G_{2\to2}\le M.
\end{equation}
On weight $w$ the target is $p^wO_w$ with $O_w$ orthogonal. Define for $w=1,2$
\begin{equation}\label{eq:capconstants}
 \begin{gathered}
 n_1=3N,\quad n_2=9N(N-1)/2,\\
 g_1=p(1-p),\quad g_2=p^2(1-p),\\
 h=e^M\quad\text{or }h=1\text{ if }G\text{ is bistochastic},\\
 \eta_w=2M\varepsilon\sqrt{n_w}/g_w,\qquad
 \delta_w=\varepsilon+\tfrac h2\eta_w^2.
 \end{gathered}
\end{equation}
When $\delta_w<p^w$, set
\begin{equation}\label{eq:capbudget}
 \begin{aligned}
 \alpha_w&=-n_w\log(1-\delta_w/p^w),\\
 \mathcal E&=\alpha_2+3(N-1)\alpha_1,\\
 S_{\max}&=[3N(-\log p)+\alpha_1]/4,\\
 B_{\max}&=3\sqrt{N(N-1)}
       [\sqrt{S_{\max}\mathcal E}+\mathcal E/8].
 \end{aligned}
\end{equation}
Every candidate in \eqref{eq:capassume} necessarily obeys
\begin{equation}\label{eq:capinequality}
 p\le\delta_1+hB_{\max}.
\end{equation}
Thus any positive $\varepsilon$ for which the opposite strict inequality holds is an explicit exclusion radius for that generator class.

To prove the estimate, $[G,E]=0$ gives $[G,E_0]=[G,E_0-E]$. Fix $P=P_w$, $Q=I-P$. The target is normal and block diagonal, with spectral distance at least $g_w$ between these blocks; for $N=2$ the chosen $g_2$ is merely conservative. In its orthonormal eigenbasis, the Sylvester denominators yield
\begin{equation}\label{eq:leakcap}
 \norm{QGP}_F,\norm{PGQ}_F
 \le\frac{\norm{[G,E_0]}_{2\to2}\sqrt{n_w}}{g_w}
 \le\eta_w.
\end{equation}
The factor is $\sqrt{n_w}$, not the square root of the full operator dimension, because the rectangular commutator block has at most $n_w$ input or output coordinates.

Write $A=PGP$, $D=QGQ$, $B=PGQ$, $C=QGP$. Variation of constants for the block exponential gives exactly
\begin{equation}\label{eq:doubleintegral}
 \begin{aligned}
 Pe^GP-e^A
 =\int_0^1\int_0^s
 e^{(1-s)A}B e^{(s-u)D}C\,Pe^{uG}P\,du\,ds.
 \end{aligned}
\end{equation}
For arbitrary capped $G$, the exponential norm factors multiply to at most $e^M$, since the time lengths sum to one. For bistochastic $G$, the semigroup and its compressions are contractions. The triangular integration region has area $1/2$, so
\[
 \norm{Pe^GP-e^A}_{2\to2}\le\tfrac h2\eta_w^2.
\]
Consequently $e^A$ is within $\delta_w$ of $p^wO_w$. Its singular values lie between $p^w-\delta_w$ and $p^w+\delta_w$, yielding
\begin{equation}\label{eq:captrace}
 |\Tr(P_wGP_w)-n_ww\log p|\le\alpha_w.
\end{equation}
This uses singular values and determinant magnitudes, not normality of $A$. Equation~\eqref{eq:shell} then gives $0\le\Delta\le\mathcal E$ and $S_1\le S_{\max}$.

The instantaneous bound underlying \eqref{eq:shelltransport} remains valid without closure. Let $F=P_1GP_1$ and let $F_0$ retain only its onsite blocks. The same Duhamel argument now gives $\norm{e^F-e^{F_0}}\le hB_{\max}$. The target has an offsite block of norm $p$, $e^{F_0}$ has none, and $e^F$ is within $\delta_1$ of the compressed target. The triangle inequality proves \eqref{eq:capinequality}. Its right side tends to zero with $\varepsilon$, so every fixed $N,p,M$ has a positive certified radius. Floating-point evaluations of the equality threshold are illustrative, not outward-rounded certificates. The general exponential factor may make the bound very small.

\section{Version-specific citation and evidence cautions}\label{app:cautions}
The inspected Kattem\"olle--Gul\'acsi--Burkard preprint~\cite{kattemolle2026} is arXiv:2602.08464v1. Its discussion of gate-frame twirling is relevant context. We do not use its broadly worded Pauli-channel iff proposition as a theorem about all GKSL logarithms: the proof's converse is formulated for a chosen Pauli--Lindblad representation. Negative Pauli eigenvalues alone do not forbid autonomy. For example, $\Ad_Z$ has Pauli spectrum $(1,-1,-1,1)$ but equals $e^{-i[(\pi/2)Z,\cdot]}$. This caution is confined to the inspected v1 wording; the final journal text was not obtained for comparison, and no assertion is made that it retains that wording. The degeneracy-aware qubit analysis of Davalos et al.~\cite{davalos2019} is the relevant embedding comparison.

The D\'iaz et al. algebra locators in this manuscript refer to arXiv:2408.02197v3, where the relevant component discussion is Lemma 4.17 and Proposition 4.18, the summary theorem is 4.21, and the two cutoff examples are 4.24--4.25. Historical v1 numbering is not used with an unversioned citation. Its verified record identifies acceptance in \emph{Annales de l'Institut Fourier}, but no final volume, pages, or journal DOI are invented.

The accompanying source ledger records access, version pins, and section-level inspection. It distinguishes cached full texts, the Russian Denisov corollary inspected through MathNet, and background references whose primary texts were unavailable. Literature coverage is bounded and does not certify priority.

\bibliographystyle{unsrtnat}
\bibliography{references}

\begin{thebibliography}{27}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Gorini et~al.(1976)Gorini, Kossakowski, and Sudarshan]{gks1976}
Vittorio Gorini, Andrzej Kossakowski, and E.~C.~G. Sudarshan.
\newblock {Completely positive dynamical semigroups of N-level systems}.
\newblock \emph{Journal of Mathematical Physics}, 17\penalty0 (5):\penalty0
  821--825, 1976.
\newblock \doi{10.1063/1.522979}.

\bibitem[Lindblad(1976)]{lindblad1976}
G.~Lindblad.
\newblock {On the generators of quantum dynamical semigroups}.
\newblock \emph{Communications in Mathematical Physics}, 48\penalty0
  (2):\penalty0 119--130, 1976.
\newblock \doi{10.1007/bf01608499}.

\bibitem[Wolf et~al.(2008)Wolf, Eisert, Cubitt, and Cirac]{wolf2008snapshot}
M.~M. Wolf, J.~Eisert, T.~S. Cubitt, and J.~I. Cirac.
\newblock {Assessing Non-Markovian Quantum Dynamics}.
\newblock \emph{Physical Review Letters}, 101\penalty0 (15):\penalty0 150402,
  2008.
\newblock \doi{10.1103/physrevlett.101.150402}.

\bibitem[Cubitt et~al.(2012)Cubitt, Eisert, and Wolf]{cubitt2012}
Toby~S. Cubitt, Jens Eisert, and Michael~M. Wolf.
\newblock {The Complexity of Relating Quantum Channels to Master Equations}.
\newblock \emph{Communications in Mathematical Physics}, 310\penalty0
  (2):\penalty0 383--418, 2012.
\newblock \doi{10.1007/s00220-011-1402-y}.

\bibitem[Schnell et~al.(2020)Schnell, Eckardt, and Denisov]{schnell2020}
Alexander Schnell, Andr{\'e} Eckardt, and Sergey Denisov.
\newblock {Is there a Floquet Lindbladian?}
\newblock \emph{Physical Review B}, 101\penalty0 (10):\penalty0 100301, 2020.
\newblock \doi{10.1103/physrevb.101.100301}.

\bibitem[Dinc et~al.(2025)Dinc, Eckardt, and Schnell]{dinc2025}
G{\"o}rkem~D. Dinc, Andr{\'e} Eckardt, and Alexander Schnell.
\newblock {Effective Floquet Lindblad generators from spectral unwinding}.
\newblock \emph{Physical Review A}, 111:\penalty0 062216, 2025.
\newblock \doi{10.1103/x2qh-12gg}.

\bibitem[Di~Bartolomeo et~al.(2023)Di~Bartolomeo, Vischi, Cesa, Wixinger,
  Grossi, Donadi, and Bassi]{dibartolomeo2023}
Giovanni Di~Bartolomeo, Michele Vischi, Francesco Cesa, Roman Wixinger, Michele
  Grossi, Sandro Donadi, and Angelo Bassi.
\newblock {Noisy gates for simulating quantum computers}.
\newblock \emph{Physical Review Research}, 5\penalty0 (4):\penalty0 043210,
  2023.
\newblock \doi{10.1103/physrevresearch.5.043210}.

\bibitem[Malekakhlagh et~al.(2025)Malekakhlagh, Seif, Puzzuoli, Govia, and
  van~den Berg]{malekakhlagh2025}
Moein Malekakhlagh, Alireza Seif, Daniel Puzzuoli, Luke C.~G. Govia, and Ewout
  van~den Berg.
\newblock {Efficient Lindblad synthesis for noise model construction}.
\newblock \emph{npj Quantum Information}, 11\penalty0 (1):\penalty0 191, 2025.
\newblock \doi{10.1038/s41534-025-01139-1}.

\bibitem[Kattem{\"o}lle et~al.(2026)Kattem{\"o}lle, Gul{\'a}csi, and
  Burkard]{kattemolle2026}
Joris Kattem{\"o}lle, Bal{\'a}zs Gul{\'a}csi, and Guido Burkard.
\newblock {Non-Markovianity induced by Pauli twirling}.
\newblock \emph{npj Quantum Information}, 12\penalty0 (1):\penalty0 138, 2026.
\newblock \doi{10.1038/s41534-026-01345-5}.

\bibitem[Wolf and Cirac(2008)]{wolfcirac2008}
Michael~M. Wolf and J.~Ignacio Cirac.
\newblock {Dividing Quantum Channels}.
\newblock \emph{Communications in Mathematical Physics}, 279\penalty0
  (1):\penalty0 147--168, 2008.
\newblock \doi{10.1007/s00220-008-0411-y}.

\bibitem[Wang et~al.(2020)Wang, Piazza, and Luitz]{wang2020}
Kevin Wang, Francesco Piazza, and David~J. Luitz.
\newblock {Hierarchy of Relaxation Timescales in Local Random Liouvillians}.
\newblock \emph{Physical Review Letters}, 124\penalty0 (10):\penalty0 100604,
  2020.
\newblock \doi{10.1103/physrevlett.124.100604}.

\bibitem[Fagnola and Rebolledo(2015)]{fagnolarebolledo2015}
Franco Fagnola and Rolando Rebolledo.
\newblock {Entropy Production for Quantum Markov Semigroups}.
\newblock \emph{Communications in Mathematical Physics}, 335\penalty0
  (2):\penalty0 547--570, 2015.
\newblock \doi{10.1007/s00220-015-2320-1}.

\bibitem[D{\'i}az et~al.(2026)D{\'i}az, Liendo, Manzano-Flores, and
  Regeta]{diaz2026}
Roberto D{\'i}az, Alvaro Liendo, Gonzalo Manzano-Flores, and Andriy Regeta.
\newblock {The Automorphism groups of zero-dimensional monomial algebras},
  2026.
\newblock URL \url{https://arxiv.org/abs/2408.02197v3}.
\newblock Final version, accepted in Annales de l'Institut Fourier.

\bibitem[Davydov et~al.(2022)Davydov, Jafarpour, and Bullo]{davydov2022}
Alexander Davydov, Saber Jafarpour, and Francesco Bullo.
\newblock Non-{Euclidean} contraction theory for robust nonlinear stability.
\newblock \emph{IEEE Transactions on Automatic Control}, 2022.
\newblock \doi{10.1109/TAC.2022.3183966}.
\newblock URL \url{https://arxiv.org/abs/2103.12263}.
\newblock Inspected preprint arXiv:2103.12263v4 (2022).

\bibitem[Oszmaniec and Brod(2018)]{oszmaniec2018}
Micha{\l} Oszmaniec and Daniel~J. Brod.
\newblock {Classical simulation of photonic linear optics with lost particles}.
\newblock \emph{New Journal of Physics}, 20:\penalty0 092002, 2018.
\newblock \doi{10.1088/1367-2630/aadfa8}.

\bibitem[Davalos et~al.(2019)Davalos, Ziman, and Pineda]{davalos2019}
David Davalos, Mario Ziman, and Carlos Pineda.
\newblock {Divisibility of qubit channels and dynamical maps}.
\newblock \emph{Quantum}, 3:\penalty0 144, 2019.
\newblock \doi{10.22331/q-2019-05-20-144}.

\bibitem[Culver(1966)]{culver1966}
Walter~J. Culver.
\newblock {On the existence and uniqueness of the real logarithm of a matrix}.
\newblock \emph{Proceedings of the American Mathematical Society}, 17\penalty0
  (5):\penalty0 1146--1151, 1966.
\newblock \doi{10.1090/s0002-9939-1966-0202740-6}.

\bibitem[Higham(2008)]{higham2008}
Nicholas~J. Higham.
\newblock \emph{{Functions of Matrices: Theory and Computation}}.
\newblock Society for Industrial and Applied Mathematics, Philadelphia, 2008.
\newblock \doi{10.1137/1.9780898717778}.

\bibitem[Deschamps et~al.(2016)Deschamps, Fagnola, Sasso, and
  Umanit{\`a}]{deschamps2016}
Julien Deschamps, Franco Fagnola, Emanuela Sasso, and Veronica Umanit{\`a}.
\newblock {Structure of uniformly continuous quantum Markov semigroups}.
\newblock \emph{Reviews in Mathematical Physics}, 28\penalty0 (01):\penalty0
  1650003, 2016.
\newblock \doi{10.1142/s0129055x16500033}.

\bibitem[Hasen{\"o}hrl and Caro(2023)]{hasenoehrl2023}
Markus Hasen{\"o}hrl and Matthias~C. Caro.
\newblock On the generators of quantum dynamical semigroups with invariant
  subalgebras.
\newblock \emph{Open Systems \& Information Dynamics}, 30\penalty0
  (1):\penalty0 2350001, 2023.
\newblock \doi{10.1142/S1230161223500014}.
\newblock URL \url{https://arxiv.org/abs/2202.06812v2}.

\bibitem[Filippov et~al.(2017)Filippov, Piilo, Maniscalco, and
  Ziman]{filippov2017collision}
S.~N. Filippov, J.~Piilo, S.~Maniscalco, and M.~Ziman.
\newblock {Divisibility of quantum dynamical maps and collision models}.
\newblock \emph{Physical Review A}, 96\penalty0 (3):\penalty0 032111, 2017.
\newblock \doi{10.1103/physreva.96.032111}.

\bibitem[Filippov et~al.(2020)Filippov, Glinov, and
  Lepp{\"a}j{\"a}rvi]{filippov2020phase}
S.~N. Filippov, A.~N. Glinov, and L.~Lepp{\"a}j{\"a}rvi.
\newblock {Phase Covariant Qubit Dynamics and Divisibility}.
\newblock \emph{Lobachevskii Journal of Mathematics}, 41\penalty0 (4):\penalty0
  617--630, 2020.
\newblock \doi{10.1134/s1995080220040095}.

\bibitem[Chru{\'s}ci{\'n}ski et~al.(2021)Chru{\'s}ci{\'n}ski, Kimura,
  Kossakowski, and Shishido]{chruscinski2021}
Dariusz Chru{\'s}ci{\'n}ski, Gen Kimura, Andrzej Kossakowski, and Yasuhito
  Shishido.
\newblock {Universal Constraint for Relaxation Rates for Quantum Dynamical
  Semigroup}.
\newblock \emph{Physical Review Letters}, 127\penalty0 (5):\penalty0 050401,
  2021.
\newblock \doi{10.1103/physrevlett.127.050401}.

\bibitem[Khatri et~al.(2020)Khatri, Sharma, and Wilde]{khatri2020}
Sumeet Khatri, Kunal Sharma, and Mark~M. Wilde.
\newblock {Information-theoretic aspects of the generalized amplitude-damping
  channel}.
\newblock \emph{Physical Review A}, 102\penalty0 (1):\penalty0 012401, 2020.
\newblock \doi{10.1103/physreva.102.012401}.

\bibitem[Denisov(1988)]{denisov1988russian}
L.~V. Denisov.
\newblock Infinitely divisible markov mappings in quantum theory of
  probability.
\newblock \emph{Teoriya Veroyatnostei i ee Primeneniya}, 33\penalty0
  (2):\penalty0 417--420, 1988.
\newblock URL \url{https://www.mathnet.ru/eng/tvp3613}.
\newblock Russian original; Corollary 4.

\bibitem[Denisov(1989)]{denisov1989}
L.~V. Denisov.
\newblock {Infinitely Divisible Markov Mappings in Quantum Probability Theory}.
\newblock \emph{Theory of Probability \& Its Applications}, 33\penalty0
  (2):\penalty0 392--395, 1989.
\newblock \doi{10.1137/1133064}.

\bibitem[Bhat et~al.(2020)Bhat, Hillier, Mallick, and U.]{bhat2020}
B.~V.~Rajarama Bhat, Robin Hillier, Nirupama Mallick, and Vijaya~Kumar U.
\newblock {Roots of completely positive maps}.
\newblock \emph{Linear Algebra and its Applications}, 587:\penalty0 143--165,
  2020.
\newblock \doi{10.1016/j.laa.2019.10.027}.

\end{thebibliography}

\par\smallskip\noindent\textit{Manuscript license.} \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}. Copyright \textcopyright\ 2026 Mark Gladden.
\end{document}